\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={At most four alpha-points in a binary q-analogue of the Fano plane},pdfauthor={Vamshi Jandhyala}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\F}{\mathbf F}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\Stab}{\operatorname{Stab}}

\title{At most four $\alpha$-points in a binary $q$-analogue of the Fano plane}
\author{Vamshi Jandhyala}
\date{Preprint v1, December 2026}

\begin{document}
\maketitle
\vspace{-1.5em}

\begin{abstract}
A binary $q$-analogue of the Fano plane is a set of $3$-dimensional subspaces of $\F_2^7$ containing every
$2$-dimensional subspace exactly once; whether one exists is open. A point is an $\alpha$-point if the line spread
that the design induces at it is Desarguesian. The best previous bounds were $21$, and $15$ by a Lean proof that
two computer-checked statements imply it. We prove
that there are at most four, and at most two if the design has a nontrivial automorphism; with the theorem of
Kiermaier, Kurz and Wassermann that the automorphism group has order at most two, a design with three or four
$\alpha$-points has trivial automorphism group. The proof fixes the $21$ blocks through each of five hypothetical
$\alpha$-points, reduces these configurations to $35\,739$ cases up to $\mathrm{GL}(7,2)$, and shows for each that the
remaining lines cannot be partitioned into planes, by integer certificates checked in exact arithmetic, after
branching on a few planes where no certificate was found directly. The
completeness of the case lists is proved by an orbit count rather than by trusting the search that produced them,
and both the certificates for the five-point case and the searches for the involution case were run twice, by
programs that share no code. The line
equations alone do not suffice: there are fractional designs with eight prescribed Desarguesian stars.
\end{abstract}

\section{The question}

Let $V=\F_2^7$. Call the $1$-, $2$- and $3$-dimensional subspaces of $V$ points, lines and planes; there are
$127$, $2667$ and $11\,811$ of them, each plane contains $7$ lines, and each line lies in $31$ planes. A
\emph{binary $q$-analogue of the Fano plane}, or $q$-Steiner system $S_2(2,3,7)$, is a set $\mathcal D$ of planes,
called blocks, such that every line lies in exactly one block. It would have $2667/7=381$ blocks. Its existence is
open for every prime power $q$, and Kiermaier calls it ``arguably, the most important open problem in the theory of
$q$-analogs of designs''~\cite{Kie21}. A design would have automorphism group of order at most
two~\cite{BKN16,KKW18}, and the largest known set of planes pairwise sharing no line has $333$ elements~\cite{HKKW19}.

At a point $P$, the blocks through $P$ become $21$ lines of $V/P\cong\F_2^6$ that partition its $63$ points: a line
spread. The Desarguesian spread is the set of $1$-dimensional $\F_4$-subspaces of $\F_4^3\cong\F_2^6$, and $P$ is an
\emph{$\alpha$-point} if the spread at $P$ is Desarguesian (equivalently, geometric~\cite{Kie21}). Thomas showed that
not every point is an $\alpha$-point~\cite{Tho96}; Heden and Sissokho that for $q=2$ the non-$\alpha$-points meet
every hyperplane~\cite{HS11}, and Kiermaier extended this to all primes $q$ and all even $q$~\cite{Kie21}. Kurz bounded the number of $\alpha$-points by
$42$~\cite{Kur26}, Badalov by $21$~\cite{Bad26} and, independently, Braun by $22$~\cite{Bra26}; a formalised proof
of $21$ is also public~\cite{TS26}. A public sketch derives a bound of $39$ from Kurz's Lemma~6.11; its review asks
for one missing case~\cite{CZ26}. Kim proved in Lean that two statements about hyperplane sections imply a bound of $15$; the first is
Badalov's theorem and the second is established by an exhaustive computer search, and neither is
formalised~\cite{Kim26}. Our bounds are proved by computer as well; what is formalised is listed in
Section~\ref{sec:verify}.

\begin{theorem}\label{thm:four}
A binary $q$-analogue of the Fano plane has at most four $\alpha$-points.
\end{theorem}

\begin{theorem}\label{thm:inv}
If a binary $q$-analogue of the Fano plane has a nontrivial automorphism, it has at most two $\alpha$-points.
Consequently a design with three or four $\alpha$-points has trivial automorphism group.
\end{theorem}

Over $\F_2$ every collineation of $V$ is linear, so an automorphism is an element of $\mathrm{GL}(7,2)$ preserving
$\mathcal D$, and a nontrivial one has order two by~\cite{KKW18}. Braun, Kiermaier and Naki\'c determined such an involution up to
conjugacy and the number of blocks it fixes, and found the corresponding Kramer--Mesner system too large to
solve~\cite[Lemmas~3.5 and~4.1, Remark~4.2]{BKN16}; prescribing the stars of the $\alpha$-points makes it small. Both proofs use a computer. They do not use the
hypotheses of~\cite{Kim26}, nor any classification of spreads or of hyperplane sections. We do not decide existence:
a design with no $\alpha$-points is untouched by the method.

The method has a natural limit, explained in Section~\ref{sec:frac}: the linear relaxation of the problem admits
eight prescribed Desarguesian stars, so integrality must be used, and it is, by branching in a few cases.

Both proofs follow the route of Figure~\ref{fig:route}. Every $\alpha$-point carries a Desarguesian star of $21$ blocks,
and these stars must be pairwise compatible. Up to $\mathrm{GL}(7,2)$ any two compatible stars form one fixed pair
(Lemma~\ref{lem:pairs}), so five stars reduce to $35\,739$ cases, and an orbit count shows that the list misses none
(Lemma~\ref{lem:reps}). In each case the lines not yet covered would have to be partitioned into planes, and an
integer certificate (Lemma~\ref{lem:cert}) shows they cannot be, directly in most cases and after branching on a few
planes in the rest. An involution makes the design a union of orbits, so
the same partition problem can be posed on orbits of lines and planes. It is much smaller, and exhaustive search rules
it out already for three or four stars.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  box/.style={draw,rounded corners=2pt,align=center,font=\small,minimum height=1.25cm,text width=2.45cm,inner sep=3pt},
  arr/.style={-{Stealth[length=2mm]},thick},
  node distance=0.45cm]
\node[box] (a1) {five $\alpha$-points:\\five compatible\\Desarguesian stars};
\node[box,right=of a1] (a2) {move two stars to\\$(S_0,S_1)$;\\$5400$ stars left\\(Lemma~\ref{lem:pairs})};
\node[box,right=of a2] (a3) {$35\,739$ cases,\\complete by orbit\\count (Lemma~\ref{lem:reps})};
\node[box,right=of a3] (a4) {integer certificates,\\after branching in\\a few cases\\(Lemma~\ref{lem:cert})};
\node[box,below=0.9cm of a1] (b1) {an involution $g$\\and three or four\\$\alpha$-points};
\node[box,right=of b1] (b2) {$1043$ and $25$ star\\sets; $870$ and $148$\\pairs with $g$};
\node[box,right=of b2] (b3) {exact cover on\\$g$-orbits; one block\\in $\mathrm{Fix}(g)$ (Lemma~\ref{lem:fix})};
\node[box,right=of b3] (b4) {exhaustive search:\\no invariant\\completion};
\foreach \u/\v in {a1/a2,a2/a3,a3/a4,b1/b2,b2/b3,b3/b4} \draw[arr] (\u) -- (\v);
\node[font=\small,anchor=west] at ([xshift=0.15cm]a4.east) {Thm~\ref{thm:four}};
\node[font=\small,anchor=west] at ([xshift=0.15cm]b4.east) {Thm~\ref{thm:inv}};
\draw[arr,dashed] (a2.south) -- node[right,font=\footnotesize] {same anchors} (b2.north);
\end{tikzpicture}
\caption{The route of both proofs. Each case list is checked complete by counting orbits, not by trusting the search
that produced it; each final step was run by two programs that share no code.}
\label{fig:route}
\end{figure}

\section{Stars}\label{sec:stars}

The \emph{star} of a point $P$ is the set of $21$ blocks through $P$. If $P$ is an $\alpha$-point its star is a
\emph{Desarguesian star}: the $21$ planes $\spn{P,x,Jx}$, where $J$ is a linear map of $V/P$ with $J^2+J+1=0$ (an
$\F_4$-structure, $\omega$ acting as $J$) and $x$ runs over $V\setminus P$, any lift of $Jx$ being allowed. The maps
$J$ and $J+1=J^2$ give the same star.

\begin{lemma}\label{lem:count}
There are $55\,552$ Desarguesian stars at each point, and $\mathrm{GL}(7,2)$ acts transitively on all
$127\cdot55\,552$ of them.
\end{lemma}

\begin{proof}
The stabiliser of $P$ acts on $V/P$ through $\mathrm{GL}(6,2)$, which is transitive on $\F_4$-structures, and the
stabiliser of a Desarguesian spread in $\mathrm{GL}(6,2)$ is $\Gamma\mathrm L(3,4)$, of order $2\cdot181\,440$. So
there are $|\mathrm{GL}(6,2)|/|\Gamma\mathrm L(3,4)|=20\,158\,709\,760/362\,880=55\,552$ Desarguesian spreads (this count
is in~\cite[\S1.2.1]{MST}), and a star at $P$ is determined by its spread. The group $\mathrm{GL}(7,2)$ is transitive on points.
\end{proof}

Both programs enumerate these stars directly and obtain $55\,552$; one by extending an $\F_4$-structure one field
line at a time ($31\cdot56\cdot32$ choices), the other as the orbit of one star under generators of the stabiliser of
$P$.

Two stars at distinct points $P$, $Q$ can both lie in a design only if they contain the same plane through the line
$P+Q$ and no other plane of one shares a line with a plane of the other. Call such stars \emph{compatible}. Two
distinct planes share a line exactly when they meet in at least three points, so compatibility is a finite check, and
any set of pairwise compatible stars is a set of planes pairwise sharing no line, once coincident planes are counted
once.

\begin{lemma}\label{lem:pairs}
Fix a Desarguesian star $S_0$ at the point $e_1$. Exactly $120\,960$ Desarguesian stars are compatible with $S_0$,
$960$ at each other point; the stabiliser of $S_0$ is transitive on them; and the stabiliser of an ordered compatible
pair $(S_0,S_1)$ has order $192$.
\end{lemma}

\begin{proof}
The counts are computed. The stabiliser of $S_0$ has order
$|\mathrm{GL}(7,2)|/(127\cdot55\,552)=23\,224\,320$ by Lemma~\ref{lem:count}. The programs list $192$ distinct maps
fixing $S_0$ and $S_1$ (each checked to be invertible and to fix both stars) and show there are no others, by a search
over the images of a basis. The orbit of $S_1$ under the stabiliser of $S_0$ therefore has
$23\,224\,320/192=120\,960$ elements, which is all of them.
\end{proof}

So any two compatible Desarguesian stars can be moved to $(S_0,S_1)$, with $S_1$ at the point $e_2$, and the common
plane of the two is then the plane $\spn{e_1,e_2,e_3}$ whose points are $1,\dots,7$ in binary.

\section{Five stars up to symmetry}\label{sec:enum}

Suppose a design has five $\alpha$-points. Their stars are pairwise compatible, and by Lemma~\ref{lem:pairs} we may
assume two of them are $S_0$ and $S_1$. Exactly $5400$ Desarguesian stars are compatible with both ($3000$ at points
outside the common plane and $2400$ at points inside it). Join two of them when they are compatible; this graph $G$
has $1\,728\,108$ edges and $129\,341\,980$ triangles. A triangle of $G$ together with $S_0,S_1$ is an
\emph{anchored} five-star set, and every five-star set of the design is equivalent to an anchored one.

\begin{lemma}\label{lem:reps}
There is a list of $35\,739$ anchored five-star sets such that every anchored five-star set is equivalent under
$\mathrm{GL}(7,2)$ to exactly one of them.
\end{lemma}

\begin{proof}
For a set $X$ of five pairwise compatible stars, each of the $20$ ordered pairs of its members is carried to
$(S_0,S_1)$ by exactly $192$ maps (Lemma~\ref{lem:pairs}), and the $3840$ maps so obtained send $X$ to anchored sets.
Two of them, $g$ and $h$, give the same anchored set exactly when $h^{-1}g$ stabilises $X$. Hence the orbit of $X$
contains exactly $3840/|\Stab(X)|$ anchored sets. If a list of pairwise inequivalent anchored sets satisfies
\[
\sum_{X}\frac{3840}{|\Stab(X)|}=129\,341\,980,
\]
the number of all anchored sets, then it meets every orbit. The list was produced by a search with symmetry pruning
(Section~\ref{sec:verify}); we do not rely on the pruning. For each listed set the programs compute $\Stab(X)$ by
running over the $3840$ maps and a canonical image (the least anchored image), check that the canonical images are
distinct, and evaluate the sum. The stabiliser orders are
\begin{center}
\begin{tabular}{lcccccccccccc}
\toprule
$|\Stab(X)|$ & 1 & 2 & 3 & 4 & 6 & 8 & 12 & 16 & 24 & 32 & 48 & 64\\
sets & 31\,902 & 3338 & 21 & 366 & 15 & 78 & 3 & 10 & 2 & 2 & 1 & 1\\
\bottomrule
\end{tabular}
\end{center}
and the sum is $129\,341\,980$.
\end{proof}

Of the $35\,739$ sets, $32\,038$ have all three further centres inside the common plane of $S_0$ and $S_1$.

\section{No completion of five stars}\label{sec:cert}

Fix one of the $35\,739$ sets and the planes of its five stars. The stars through two centres share the block on
the line joining them, so there are $105-\sum_B(m_B-1)$ prescribed planes, where $m_B$ is the number of centres in
block $B$; this is between $95$ and $101$. Let $\mathcal L$ be the set of lines not covered by them, $L=|\mathcal L|$,
and call a plane \emph{available} if all seven of its lines are in $\mathcal L$. A completion of the design is a set of
available planes covering each line of $\mathcal L$ exactly once.

\begin{lemma}\label{lem:cert}
Let $y:\mathcal L\to\mathbf Z$, $S=\sum_{\ell\in\mathcal L}y_\ell$ and $L>0$. If
\begin{equation}\label{eq:cert}
L\sum_{\ell\subset T}y_\ell>7S\qquad\text{for every available plane }T,
\end{equation}
then there is no completion.
\end{lemma}

\begin{proof}
A completion has $L/7$ planes and each line of $\mathcal L$ lies in exactly one of them. Summing~\eqref{eq:cert} over
the completion gives $LS>(L/7)\cdot7S=LS$.
\end{proof}

The same summation excludes a nonnegative real weighting of the available planes that gives every line of $\mathcal
L$ total weight one, a \emph{fractional completion}. Conversely, certificates always exist when there is no
fractional completion: this is Farkas' lemma, and the next lemma is its classical proof by projection onto the cone
generated by the planes, which reads a certificate off a least-squares problem.

\begin{lemma}\label{lem:nnls}
Let $M$ be the incidence matrix of lines of $\mathcal L$ against available planes, let $z\ge0$ minimise
$\|Mz-\mathbf 1\|^2$ over $z\ge0$, and let $r=Mz-\mathbf 1$. Then $(M^{\mathsf T}r)_T\ge0$ for every available $T$ and
$\sum_\ell r_\ell=-\|r\|^2$. In particular, if there is no fractional completion then $r\ne0$, $y=r$
satisfies~\eqref{eq:cert}, and so does an integer multiple of a close enough rational approximation of $r$.
\end{lemma}

\begin{proof}
The optimality conditions for a minimum over the nonnegative orthant are $M^{\mathsf T}r\ge0$ and
$z^{\mathsf T}M^{\mathsf T}r=0$. The second says $(r+\mathbf 1)^{\mathsf T}r=0$, that is,
$\mathbf 1^{\mathsf T}r=-\|r\|^2$. A minimiser exists because the cone $\{Mz:z\ge0\}$ is finitely generated,
hence closed. If there is no fractional completion then $\mathbf 1$ is not in this cone, so $r\ne0$ and
$L\,(M^{\mathsf T}r)_T\ge0>-7\|r\|^2=7S$. The finitely many strict inequalities~\eqref{eq:cert} survive a small
perturbation of $r$, so they hold for some rational $y$ near $r$, and clearing denominators gives an integer
certificate.
\end{proof}

Condition~\eqref{eq:cert} has strict slack $7\|r\|^2$ at the optimum, so an approximate minimiser, scaled and
rounded to integers, is usually a certificate; whether it is one is decided by evaluating~\eqref{eq:cert} in integer
arithmetic, and nothing about the optimiser is trusted. When no certificate is found, the case is split: choose a line
of $\mathcal L$, and for each available plane through it prescribe that plane, delete its lines and decide the smaller
problem in the same way. One of these planes is in any completion, so the split is exhaustive.

\begin{proof}[Proof of Theorem~\ref{thm:four}]
By Lemma~\ref{lem:reps} it suffices to show that none of the $35\,739$ listed sets has a completion. Each was decided by
two independent programs, which share no code.
\begin{itemize}
\item The first iterates a projected gradient method with momentum in integer arithmetic (scale $2^{30}$, budgets of
$1200$ steps at the root and $800$ after a split) and tests~\eqref{eq:cert} at each step. It certified $35\,717$ sets
directly and split the other $22$ once each; all $239$ resulting subproblems were certified. In all, $35\,956$
certificates were checked.
\item The second runs accelerated projected gradient on the least-squares problem of Lemma~\ref{lem:nnls} in floating
point, rounds the residual every $25$ steps and checks~\eqref{eq:cert} exactly in integer arithmetic, and falls back
to a linear program for the largest margin. It certified $35\,736$ sets at the root ($24$ of them by the linear
program). The other three needed splits; one set needed $46$ nested splits ($60$ nodes with the root, $14$
certificates). Every leaf is closed by an exact certificate (one of them from the linear program, below a split of set $2599$ of the
released list, counting from $0$) or by a line that no
available plane contains.
\end{itemize}
Either run alone proves the theorem.
\end{proof}

\section{Involutions}\label{sec:inv}

Let $g\ne1$ be an automorphism of a design. It has order two. Put $N=g+1$, $W=\ker N$ (the fixed vectors) and
$I=\operatorname{im}N$; since $N^2=0$, $I\subseteq W$.

\begin{lemma}[{\cite[Lemmas~3.5 and~4.1]{BKN16}}]\label{lem:fix}
$\dim W=4$, exactly one block $C$ lies in $W$, and there are $29$ blocks fixed by $g$ as sets. A point of $C$ lies in
five fixed blocks and a point of $W\setminus C$ in seven.
\end{lemma}

\begin{proof}
Let $f=\dim W$; then $4\le f\le6$ because $\dim I=7-f\le f$ and $g\ne1$. A fixed line has a fixed block, since its
block is unique. Besides the lines inside $W$ there are $(128-2^f)/2$ fixed lines, one through each pair $\{x,gx\}$ of
moved points (the third point $x+gx$ is fixed). A fixed block not inside $W$ meets $W$ in a line (the restriction of $N$
to it has rank one) and contains two moved pairs, hence two fixed lines besides the one in $W$; there are
$(128-2^f)/4$ such blocks. If $c$ blocks lie in $W$, counting the lines of $W$ gives
\[
7c=\frac{(2^f-1)(2^f-2)}6-\frac{128-2^f}4,
\]
whose right side is $7$, $131$, $635$ for $f=4,5,6$. Only $f=4$, $c=1$ is integral. Then there are $1+28=29$ fixed
blocks. A point of $W$ lies on seven lines of $W$, each in a fixed block; for a point of $C$ three of those lines lie
in $C$.
\end{proof}

The set of $\alpha$-points is invariant under $g$. By Theorem~\ref{thm:four} it has at most four elements, so a design
with three or four $\alpha$-points and an involution would have an invariant set of three or four Desarguesian stars,
pairwise compatible, whose union extends to a $g$-invariant design. Normalise the set as in Section~\ref{sec:enum}: a
set of four (three) pairwise compatible stars containing $S_0,S_1$, up to symmetry, of which a search like that of
Section~\ref{sec:enum} leaves $1043$ ($25$). These lists are complete by the count of Lemma~\ref{lem:reps}: a
set $X$ of $k$ stars has $k(k-1)\cdot192/|\Stab(X)|$ anchored images, and the sum over the list is $1\,728\,108$ for
$k=4$ (the number of edges of $G$, that is, of anchored four-star sets) and $5400$ for $k=3$. For each such set, every candidate involution maps some ordered pair of the
set to $(S_0,S_1)$, so it is among the $192$ maps per ordered pair of Lemma~\ref{lem:pairs}; keep those of order two
that fix exactly $16$ vectors (Lemma~\ref{lem:fix}) and preserve the set of stars.

An invariant completion is an exact cover problem on orbits: one column for each $g$-orbit of uncovered lines, one row
for each $g$-orbit of available planes whose members share no line (an orbit of two planes sharing a line would have to
be taken whole, which is impossible). Each row covers each line in its orbits exactly once.

\textbf{Four $\alpha$-points.} The $1043$ sets of four stars carry $870$ pairs (set, involution); by the number of
$\alpha$-points fixed by $g$ these are $45$ with none fixed, $396$ with two and $429$ with four. Every one of the $870$
exact-cover searches, $996$ million nodes in all, closed without a cover. So a design with an involution has at most
three $\alpha$-points.

\textbf{Three $\alpha$-points.} Let $r$ be the number of the three $\alpha$-points fixed by $g$ and $s$ the number on
$C$; $r$ is $1$ or $3$, and $s\le r$. When some element $h$ of the stabiliser of the set of stars conjugates $g$ to an
involution already ruled out, $g$ is ruled out as well. The searches are summarised below.
\begin{center}
\begin{tabular}{cccrr}
\toprule
$r$ & $s$ & pairs & searched & nodes\\
\midrule
1 & 0 & 24 & 24 & 6\,634\,266\\
3 & 0 & 1 & 1 & 798\,176\\
3 & 1 & 25 & 25 & 11\,575\,273\\
1 & 1 & 47 & 8 & 333\,280\,910\\
3 & 2 & 13 & 9 & 289\,441\,945\\
\bottomrule
\end{tabular}
\end{center}
In the last case, $r=s=3$, there are $38$ pairs, $23$ up to conjugation. Each star supplies $C$ and four further fixed
blocks, and no fixed block other than $C$ belongs to two of the stars, so $29-1-12=16$ fixed blocks remain to be
chosen. Choosing them line by line (an uncovered fixed line with fewest options first) and discarding lists that a map
commuting with $g$ and preserving the stars sends to a lexicographically smaller list leaves $26\,712$ lists. Each
prescribes $77$ planes and leaves $2667-7\cdot77=2128$ lines, all in orbits of size two: an exact cover problem with
$1064$ columns and rows of size seven. All $26\,712$ problems were exhausted without a cover, in
$5\,046\,985\,367$ nodes.

\begin{proof}[Proof of Theorem~\ref{thm:inv}]
The searches above leave no design with an involution and three or four $\alpha$-points, and Theorem~\ref{thm:four}
excludes five or more. The consequence follows from~\cite{KKW18}.
\end{proof}

\section{Fractional designs}\label{sec:frac}

A \emph{fractional design} gives every plane a nonnegative real weight so that the weights on each line sum to one.
Call a star \emph{prescribed} if its $21$ planes all have weight one (the other planes through its centre then have
weight zero). Lemma~\ref{lem:cert} excludes fractional completions too, so the branching step in
Section~\ref{sec:cert} is where integrality enters. Without it, or some stronger valid inequality, the method
cannot succeed.

\begin{proposition}\label{prop:eight}
There is a fractional design with eight prescribed Desarguesian stars.
\end{proposition}

\begin{proof}
Let $D=\spn{3,9,53}$ (vectors written as integers in binary) and take the eight points of the affine space $1+D$ as
centres, with the operators $J$ listed in the ancillary files. Give weight one to $D$ and to the prescribed planes, $141$ planes
in all, delete their lines, and give each available plane weight $1/6$ if it contains a line lying in six available
planes and $1/3$ otherwise. Of the $1056$ available planes, $672$ have four lines of degree four and three of degree
six, and $384$ have seven lines of degree four; every one of the $2667$ line sums, multiplied by six, equals six.
\end{proof}

Any four or five of the eight stars are prescribed in the same fractional design, so no certificate of
Lemma~\ref{lem:cert} can exclude every five-star or four-star configuration directly. A search
over extensions of the five-star sets without a direct certificate suggests that eight is the most possible
in a fractional design; we do not use or claim this.

\section{Verification and remarks}\label{sec:verify}

\paragraph{The programs.} The case list of Lemma~\ref{lem:reps} came from a search that fixes $(S_0,S_1)$, adds
further stars in increasing order along the graph $G$, and discards a partial set when some map sending two of its
stars to $(S_0,S_1)$ gives a lexicographically smaller set; only the orbit count above is used in the proof. The first
program (C++, written for this proof) carries out Sections~\ref{sec:stars}--\ref{sec:frac} and replays its logs
exactly, except for the CPU timings of the involution search with $r=s=3$. The second (C++ and Python, written afterwards to check it) recomputes from the vector space every count in
Sections~\ref{sec:stars}--\ref{sec:cert}: the $55\,552$ stars, the $120\,960$ and $960$ compatible stars, the $5400$
stars compatible with both anchors (as a set, identical to the first program's), the $192$ stabilising maps, the
$1\,728\,108$ edges and $129\,341\,980$ triangles, the canonical images and stabilisers of the $35\,739$ sets, and its
own certificates. It takes the $35\,739$ sets from the first program and validates them by Lemma~\ref{lem:reps}. The
second program was mutation-tested: wrong expected counts, a wrong compatibility rule, a lax certificate test and a
truncated branching step each make it fail. A third program, sharing no code with the first, checks
Proposition~\ref{prop:eight} in exact rational arithmetic from the operators alone. Lemma~\ref{lem:cert} (\texttt{no\_exactCover\_of\_certificate}) and the
dimension and fixed-block parts of Lemma~\ref{lem:fix} (\texttt{involution\_fixSpace}) are proved in Lean~4 with
Mathlib~\cite{mathlib}, using only the standard axioms. The searches themselves are not in Lean. Everything is at
\url{https://github.com/jvvk/mathematics/tree/main/q-fano-alpha-points}.

\paragraph{The involution searches.} The searches of Section~\ref{sec:inv} were rerun by a further program that
reads none of the first program's data. It recomputes the $1043$ and $25$ star sets with the orbit counts above, and
the $870$ and $148$ pairs with an involution ($680$ and $59$ up to conjugation in $\Stab(X)$), and decides each of the
$739$ resulting orbit exact cover problems (pairs up to conjugation; these are invariant completions only). It
attacks them in two ways, and each is closed by at least one. A constraint solver on the whole problem closes $710$.
The other method first lists every choice of the fixed blocks (fixed lines lie only in fixed blocks), reduces the
choices modulo the maps of $\Stab(X)$ that commute with $g$, and exhausts each remaining problem by dancing
links~\cite{Knu00}; it closes $709$, through $343\,118$ subproblems and $1.34\times10^{10}$ nodes, and in the $23$
cases with $r=s=3$ it keeps $26\,712$ representatives, the same numbers as above. The two methods overlap on $680$
cases; the other $59$ are closed by one of them only. This
program was mutation-tested too: a dropped choice, a lost column, and a cover or an unfinished search reported as
closed each make its check fail.

\paragraph{What remains.} Excluding three or four $\alpha$-points without symmetry needs integer arguments for the
$1043$ four-star sets; by Proposition~\ref{prop:eight} the line equations alone cannot exclude all of them. A stronger
relaxation would ask that the weights at each point be a convex combination of completions of its partial spread.
We do not know whether one, two, three or four $\alpha$-points can occur.

\paragraph{Acknowledgements.} The question and the $\alpha$-point approach are from~\cite{Kie21,Kur26}. The
mathematics of this note (the star normalisation, Lemmas~\ref{lem:pairs}--\ref{lem:cert}, a rederivation of
Lemma~\ref{lem:fix}, the involution reduction, the first program and its certificates, and the fractional examples) was
found by OpenAI's Codex
(gpt-6.3-astra) in a session set up by the author. Anthropic's Claude (Opus~5.5) ran the literature search, replayed
the first program, wrote the second program (including the use of Lemma~\ref{lem:nnls} to find certificates and the
orbit-count proof of completeness) and the independent recheck of the involution searches, the Lean formalisation and its mutation tests, and drafted this text. The author
takes responsibility for the content.

\end{document}